\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.85in,headheight=14pt,headsep=17pt,footskip=28pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{RGB}{22,58,87}
\definecolor{link}{RGB}{15,73,103}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Sharp Realization Lengths for Finite Erd\H{o}s Discrepancy},
 pdfauthor={Junwei Gan},pdfsubject={Extremal combinatorics and discrepancy},
 pdfkeywords={Erdos discrepancy, sign sequences, lattice paths, prime numbers}}
\input{glyphtounicode}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\calC}{\mathcal C}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Nstar}{N_*}
\newcommand{\Dmin}{s_b}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\stage}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\makeatletter
\def\ps@paper{\def\@oddhead{\small\color{ink}\scshape Junwei Gan\hfil
    \upshape\itshape Finite Erd\H{o}s discrepancy\hspace{1.5em}\normalfont\small\thepage}
    \let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Sharp Realization Lengths for\\[4pt]
Finite Erd\H{o}s Discrepancy\par}
\vspace{11pt}
{\large Junwei Gan\par}
\vspace{3pt}
{\small\href{https://orcid.org/0009-0003-5095-3782}{ORCID 0009-0003-5095-3782}\par}
\end{center}
\begin{abstract}
We seek a shortest partial sign sequence whose fillings of
Erd\H{o}s discrepancy at most $b$ are precisely the $m$-bit
words with prefix counts between two prescribed paths. The
condition $b\ge m$ is necessary and sufficient for realizing
all such nonempty families. If ordinary partial sums must
exclude every unwanted filling, the sharp worst-case length
is $(2m-1)b+1$. We classify the extremal families, also when
singletons are excluded. For $b\ge m$ we compute the ordinary
minimum and a compressed minimizer in $O(m)$ arithmetic
operations. For $b\ge\max(m,2m-3)$ this template meets the
full discrepancy bound on every prescribed filling. When
every homogeneous progression may exclude fillings, we
determine both maxima and all extremizers for three slots.
The overall maximum is $3b+3$ for $b\ge3$ except at $b=4$,
where it is $14$.

We also require a single list of prime positions for all
families, each prime exceeding the realized length divided
by $b+1$. For $m\ge2$ we determine the minimum common budget
when $b\ge7m$, $m\le10$ or $b\le12$. At $m=10$ it drops from
$307$ to $300$ as $b$ rises from $14$ to $15$. For
$b\ge100\,000$ a list exists exactly when $m<b$ or $m=b$ is odd.
\end{abstract}

\section{Introduction}

Erase $m$ entries of a sign sequence. A bound on the discrepancy
determines which of the $2^m$ ways to restore them are legal.
We prescribe this entire set of legal fillings and ask for the
shortest sequence that produces it. Even three erased entries
distinguish two versions of the question. At discrepancy three,
selecting only the filling $(+,-,+)$ takes sixteen positions if
ordinary partial sums must exclude all other fillings. Twelve
suffice, and are necessary, if the even positions can help.

For a sign word $a=(a_1,\ldots,a_n)$, its Erd\H{o}s discrepancy is
\[
 D(a)=\max_{\substack{d,k\ge1\\dk\le n}}
 \left|\sum_{i=1}^k a_{id}\right|.
\]
We call $a_d,a_{2d},\ldots$ the \emph{row} of step $d$ and call
$d=1$ the \emph{ordinary row}. Tao's theorem
\cite[Corollary~1.2]{tao} rules out bounded discrepancy for an
infinite sign sequence. Hence for fixed $b$ the lengths of words
with $D(a)\le b$ are bounded, since otherwise their finitely
branching prefix tree would have an infinite branch. The finite
problem studied, for example, by Konev and Lisitsa \cite{kl} asks
how long such a word can be. Here the length is the cost of
prescribing its possible completions.

\subsection{Corridors and three minima}
Throughout, $b$ and $m$ are positive integers. Write $X_j=\sum_{i\le j}x_i$
for the prefix counts of $x\in\{0,1\}^m$, with $X_0=0$. A
\emph{corridor} is a nonempty family
\[
 \calC=\{x\in\{0,1\}^m:L_j\le X_j\le U_j\quad(0\le j\le m)\}.
\]
We use the actual minima and maxima of $X_j$ as bounds. Tightening to
these extrema preserves the family. Both paths start at zero and have
increments in $\{0,1\}$. Conversely, two ordered paths of this form
give their own extremal bounds, since each belongs to the corridor.
We write $w_j=U_j-L_j$.

A \emph{template} is a word in $\{+,-,?\}^n$ with $m$ slots
denoted by question marks. A filling $x$ inserts $2x_j-1$ at
slot $j$, counting from the left. Write $A_1$ for the fillings
passing the ordinary test at bound $b$ and $A$ for those with
$D(a)\le b$. Thus $A\subseteq A_1$. We minimize $n$ subject to
the following conditions, taking an empty minimum to be infinity.
\[
\begin{array}{lll}
 o_b(\calC)& A_1=\calC &\text{ordinary test only},\\
 \Dmin(\calC)& A_1=A=\calC &\text{faithful realization},\\
 u_b(\calC)& A=\calC &\text{unrestricted realization}.
\end{array}
\]
A template \emph{realizes} $\calC$ if $A=\calC$. In a faithful realization the ordinary row
excludes every undesired filling. Each of $o_b$
and $u_b$ is at most $\Dmin$. Only $o_b$ ignores the safety of
other rows on the desired fillings.

There is a natural interpretation of the ordinary problem.
With ones as north steps and zeros as east steps, corridors are
common-start lattice path delta-matroids in the terminology of
Bonin, Chun and Noble \cite[Section~4]{higgs}. Reversing the
coordinates turns prefix counts into suffix counts, giving
intervals in the type $C$ Gale order \cite[Lemma~2.2]{chen}.
The family of \emph{all} words of length $n$ whose ordinary sums
stay in $[-b,b]$ is itself a corridor. Fixing signs and keeping
the remaining coordinates in order gives, when nonempty, a minor
of this family. A fixed minus deletes a coordinate and a fixed
plus contracts it, upon identifying a word with its set of ones.
See \cite[Proposition~4.2]{higgs} and
\cite[Propositions~3.4--3.5]{chen}.

A related inverse construction appears in work of Bonin and
de Mier \cite[Theorem~4.2]{bdm}. By inserting steps into a
boundary path they realize every generalized Catalan matroid
as a minor of a Catalan matroid. Here the ambient family is
a two-sided strip of prescribed width $2b$, and the feasible
words may have different weights. We minimize the length of
the strip. The discrepancy problem further requires
each prescribed filling to remain safe on every other row.

\subsection{Free positions}
\begin{theorem}[Worst-case lengths]\label{thm:sharp}
All corridors on $m$ bits are realizable if and only if $b\ge m$.
For $b\ge m$,
\[
 \max_{\calC}\Dmin(\calC)=(2m-1)b+1.
\]
Precisely the two singletons with alternating signs attain this maximum.
For $m\ge2$, restricting the maximum to families of size at least two gives
\[
 \max_{|\calC|\ge2}\Dmin(\calC)=
 \begin{cases}
 3b-1 & m=2,\\
 (2m-3)b+2 & m\ge3.
 \end{cases}
\]
For $m=2$ the unique extremizer is $\{01,10\}$. For $m\ge3$ it is a
fixed alternating prefix of length $m-1$ followed by a free bit,
up to complementation.
The same maxima and the same lists of extremal families hold
with $o_b$ in place of $\Dmin$.
\end{theorem}

The existence assertion allows rejection on any row. The
sharp lower bounds concern ordinary rejection, and the upper
constructions protect every row.

A template consisting of $m$ slots, each followed by a constant
run of fixed signs (possibly empty), is specified by $m$ signed lengths. A positive entry
$v$ denotes $v$ plus signs after its slot, a negative entry
denotes $|v|$ minus signs, and zero denotes an empty leg.

\begin{theorem}[An individual corridor]\label{thm:one}
Given the two boundary paths and $b\ge m$, one can compute
$o_b(\calC)$ and the signed lengths of a minimizing template in
$O(m)$ arithmetic operations on $O(\log(2+mb))$-bit integers.
If $b\ge\max(m,2m-3)$ the algorithm returns a faithful template.
In particular $\Dmin(\calC)=o_b(\calC)$ in this range.
\end{theorem}

For three slots we can allow every row to help exclude fillings.
Call a singleton nonconstant if its only word contains both signs.

\begin{theorem}[Three unrestricted slots]\label{thm:three}
Let $b\ge3$. Over all corridors on three bits,
\[
 \max_{\calC}u_b(\calC)=T_b:=
 \begin{cases}
     14 & b=4,\\
     3b+3 & b\ne4,
 \end{cases}
 \qquad
 \max_{|\calC|\ge2}u_b(\calC)=3b+2 .
\]
Each of the six nonconstant singletons attains $T_b$. Among
nonsingletons precisely $\{100,101\}$ and $\{010,011\}$ attain
$3b+2$. Thus the overall maximum has six extremizers for
$b\ne4$ and eight for $b=4$.
\end{theorem}

\subsection{One list of prime positions}

A useful setting in which faithfulness is automatic comes from
varying large primes in a long sequence~\cite[Lemma~3]{gan}. Call a prime $p$
\emph{eligible} if $(b+1)p>n$. Any row of step $d>1$ meeting such a
slot has $d=p$, hence at most $b$ terms. All longer nonordinary rows
are fixed. Consequently, if any filling works, the ordinary test alone
decides membership. Its inequalities are bounds on the prefix counts,
so the legal fillings form a corridor.

We now require one ordered list of $m$ eligible primes
to work for \emph{all} corridors. The signs outside the list and the
length $n$ may depend on the corridor. Let $H_b(m)$ be the least
possible maximum length, or $\infty$ if no list works. Call $(b,m)$
\emph{admissible} if $m<b$ or $m=b$ is odd.

\begin{theorem}[Common prime positions]\label{thm:common}
Admissibility is necessary. For admissible pairs with $m\ge2$ the
spacing recurrence in Section~\ref{sec:spacing} gives a lower bound
$\Nstar(b,m)$ for $H_b(m)$, with equality whenever
\[
 b\ge7m\qquad\text{or}\qquad m\le10\qquad\text{or}\qquad b\le12.
\]
The two bounded ranges use a finite computation. For fixed $m\ge2$,
$H_b(m)=(2m-1)b+o(b)$ as $b\to\infty$. Among adjacent admissible
bounds in dimensions $2\le m\le10$, the only failure of strict
increase is $H_{14}(10)=307>300=H_{15}(10)$.
\end{theorem}

\begin{theorem}[A sufficient threshold for existence]\label{thm:large}
For $b\ge100\,000$, a common list of eligible primes exists
if and only if $(b,m)$ is admissible. In that case, with $M$ the
least odd integer at least $m$, we have
\[
 H_b(m)\le (160M+4)b .
\]
The list and a template for any given corridor can be constructed
deterministically in time polynomial in the numerical value of $b$.
\end{theorem}

\subsection{Proof strategy}
With the slots omitted, the fixed signs trace a walk between
moving walls. Certain turns of the prescribed paths force visits
to the walls, up to one unit. Alternating visits give the sharp
worst-case bound, and omitting a crossing identifies all equality
cases (Sections~\ref{sec:free}--\ref{sec:extrema}). For a single corridor it suffices to
retain two possible endpoints and their costs at each stage
(Section~\ref{sec:one}). Without faithfulness a local
change in a filling may be detected far from the changed slots.
Section~\ref{sec:threebits} uses the parity of the sampled positions
to control this effect.

For prescribed odd positions we first isolate an exact spacing
condition for the ordinary row. Sections~\ref{sec:spacing}--\ref{sec:finite}
show when the remaining rows can be accommodated at no extra cost.
Only the bounded ranges and the finite comparison of successive
budgets in Theorem~\ref{thm:common} use computer verification.
When $m$ approaches $b$, the last gaps may have very little room
for excursions. Section~\ref{sec:large} selects a window of primes
by a weighted sum of its gaps and controls the walks on different
scales of $d$. This gives a sufficient threshold for existence
without assuming that the spacing bound is attained.

\section{A walk between two moving bounds}\label{sec:free}

Gap $j$ starts at slot $j$ itself and ends just before the next slot,
or at the end of the template when $j=m$. Gap zero precedes the first slot.
Write $H$ for the running sum with slots omitted. In gap $j$ the
ordinary sum is $H+2X_j-j$. Hence the ordinary row accepts all
members of $\calC$ precisely when $H$ stays in
\begin{equation}\label{eq:interval}
 I_j=[\ell_j,u_j]=[-b+j-2L_j,\ b+j-2U_j].
\end{equation}
The width is $D_j=u_j-\ell_j=2(b-w_j)$, and each endpoint changes
by one between levels.

\begin{lemma}[Contacts and turns]\label{lem:turn}
Suppose $H$ stays in $I_j$ in every gap. A visit to either
$\ell_j$ or $\ell_j+1$ enforces the lower count bound at $j$.
A visit to either $u_j$ or $u_j-1$ enforces the upper bound.
Write $\lambda_j=L_j-L_{j-1}$ and $\mu_j=U_j-U_{j-1}$.
The ordinary test is exact if and only if
there are lower contacts wherever $\lambda_j=1$ and either $j=m$
or $\lambda_{j+1}=0$, and upper contacts wherever $\mu_j=0$ and
either $j=m$ or $\mu_{j+1}=1$. We call these indices the required
lower and upper turns, respectively.
\end{lemma}
\begin{proof}
Losing one unit of count decreases the sum by two. Thus a missing
lower count causes a violation even one step inside the wall. The
upper case follows by changing signs. A lower violation at a zero
increment of $L$ persists backwards to the preceding one increment,
since $X_j$ cannot decrease. It then persists forward to the end of
that run of ones, since $X_j$ grows by at most one per step.
The upper argument interchanges zeros and ones.

Conversely, take the filling given by the lower path. At a required
nonterminal turn replace its consecutive increments $10$ by $01$.
Only $X_j$ changes, decreasing by one. The new word lies outside
the corridor. Rejection by the ordinary test therefore requires
a prefix in gap $j$ at which the lower path has sum at most $-b+1$.
This is exactly a lower contact. At a terminal turn flip the last
one to zero. The same argument with signs reversed gives every
required upper contact.
\end{proof}

We use the following estimate repeatedly. For any interval of $s$
consecutive positions, the number of multiples of $d$ in it differs
from $s/d$ by at most $1-1/d$, by division with remainder. Thus a
word segment of sum $S$ with at most $r$ constant runs contributes
to row $d$ a sum of magnitude at most
\begin{equation}\label{eq:round}
 \frac{|S|}{d}+r(1-1/d).
\end{equation}
The estimate also applies when the last run is cut short.

\begin{example}\label{ex:three}
Take $b=m=3$ and prescribe the first two signs $+,-$, leaving the last
sign free. A template is
\[
                     \text{\ttfamily ?{-}{-}{-}?+++++?}.
\]
The fourth partial sum forces the first sign to be positive, and the
tenth then forces the second to be negative. Both final choices work.
The rows of steps two and three are \texttt{{-}{-}+++} and
\texttt{{-}++}, and every larger step has at most two terms.
The ordinary minimum is eleven here. For the singleton
$\{101\}$ it is sixteen, whereas the unrestricted minimum is
twelve. The least common prime budget for all thirty-five
families is eighteen.
\end{example}

\begin{proposition}[Alternating construction]\label{prop:walk}
Assume $b\ge m$. The full cube is realized faithfully by $m$ slots.
Every other corridor has a faithful template of length
\begin{equation}\label{eq:walk}
                 (2m-1)b+1-2\sum_{j=1}^m w_j .
\end{equation}
\end{proposition}
\begin{proof}
The cube assertion follows by length. Otherwise $D_j\ge2$ for every
$j$, since $w_j=b$ would force $j=b=m$ and both constant words,
which make the corridor the full cube.

Place slot one at position one. Let $h_j$ be the fixed sum at slot
$j$, and $h_{m+1}$ the terminal fixed sum. Take $h_1=0$. Label $h_2$
low if $U_1=1$, high otherwise, and alternate labels through $h_{m+1}$.
For $2\le j\le m$ put
\[
 h_j=\begin{cases}
 \max(\ell_{j-1},\ell_j)&\text{if low},\\
 \min(u_{j-1},u_j)&\text{if high}.
 \end{cases}
\]
Take $h_{m+1}=\ell_m+1$ if low and $u_m-1$ if high. In gap $j$ go
from $h_j$ to $h_{j+1}$ by a monotone sequence of fixed signs.
Each shared height is in both incident intervals, at distance zero
from its assigned wall in one and one in the other. Thus all walks
stay in their intervals. From gap two on, both walls receive contacts.
In gap one the label enforces the only potentially nontrivial bound.
This also handles $m=1$.

For a legal filling, regard a leg ending low as descending and one
ending high as ascending, even when the leg is empty. Each slot after
the first is flanked by opposite directions, so assign it to the
matching leg. This partitions the suffix after position one into at
most $m$ constant runs. Any prefix of this suffix has sum of magnitude
at most $b+1$. Position one is absent from row $d\ge2$, so
\eqref{eq:round} bounds every prefix of that row by
\[
 (b+1)/d+m(1-1/d)\le b+1/d<b+1 .
\]
The sums are integers. This proves faithfulness for the full
discrepancy problem.

For $j\ge2$ the leg length is $D_j$ less its two inward offsets.
In gap one the distance from zero to the assigned wall is $b+1$
for a forced bit and $b-1$ for a free bit, hence $b+1-2w_1$ before
subtracting the offset. Each of the $m-1$ shared heights costs one
unit in total, as does the terminal height. Adding the $m$ slots
cancels these offsets and gives \eqref{eq:walk}.
\end{proof}

\begin{lemma}[Cost of alternating signs]\label{lem:swap}
Suppose a filling passing the ordinary test begins with $r$
alternating signs, starting positive. For each $j\le r$, suppose
swapping signs $j,j+1$ produces a word failing that test, with the convention that
at $j=m$ one flips the last sign. If $r<m$, assume also that sign
$r+1$ continues the alternation. Then every ordinary prefix witnessing the rejection
at $j=r$ has length at least $(2r-1)b+1$.
\end{lemma}
\begin{proof}
An adjacent swap changes the ordinary sums only in gap $j$, by $-2$
for odd $j$ and $+2$ for even $j$. A final flip has the same effect
in the last gap. Ordinary rejection forces a sum at most $-b+1$ in each odd
gap through $r$ and at least $b-1$ in each even one. Choose a witnessing
prefix in each. The first contains a positive slot, so reaching
$-b+1$ or less costs at least $b+1$ positions. Each successive
displacement has magnitude at least $2b-2$ and includes a slot in
the wrong direction. It costs at least $2b$ positions. Adding proves
the claim.
\end{proof}

For the full cube the two constant fillings have final sums differing
by $2m$, so even unrestricted realization requires $b\ge m$.
Proposition~\ref{prop:walk} proves sufficiency and the upper bound in
Theorem~\ref{thm:sharp}. Lemma~\ref{lem:swap} with $r=m$ proves
sharpness for the alternating singleton and, by sign reversal, its
complement. We next determine all equality cases.

\section{Extremal families}\label{sec:extrema}

We complete the proof of Theorem~\ref{thm:sharp}. Throughout
$b\ge m$. All lower bounds below use only ordinary rejection.
All constructions give faithful templates. Thus each comparison
with an extremal value holds for both $o_b$ and $\Dmin$.
For $m=1$ only the two singletons need length $b+1$.

\subsection{Two slots}
For $\{01,10\}$ both legal fillings have the same ordinary sums
from slot two on. Each constant filling agrees with a legal one
until that slot. Excluding both constants therefore requires the
common walk to reach both sides, at most $-b+1$ and at least $b-1$.
The two slots cancel by the time of the first contact. At least $b-1$
fixed steps are needed by then and $2b-2$ more to cross, giving
$2+(b-1)+(2b-2)=3b-1$. Proposition~\ref{prop:walk} attains this bound.
It gives less for any noncube with total width at least two. The
remaining nonsingleton of total width one, up to complementation, has
a forced first bit and a free second bit. Use a slot, $b$ steps opposite
to the required sign and another slot. All rows of step at least two
have at most $b$ terms, and $b+2<3b-1$. For a singleton prescribing
equal signs, use two slots followed by $b+1$ copies of the opposite
sign. The last sum forces both signs, all other rows are safe by
length, and $b+3<3b+1$.

\subsection{Omitting a crossing}
Let $m\ge3$. If the first $m-1$ signs are fixed and alternating and
the last is free, choose the alternating completion.
Lemma~\ref{lem:swap} with $r=m-1$ requires at least $(2m-3)b+1$
positions before the final slot. The resulting lower bound is
\[
                        W=(2m-3)b+2 .
\]
The full cube is shorter. Say layer $j$ \emph{opens} when
$w_j=w_{j-1}+1$, equivalently $(\lambda_j,\mu_j)=(0,1)$.
If layer $m$ opens in a noncube, omit the last leg of
Proposition~\ref{prop:walk}. Neither terminal bound requires a contact.
Both walls moved inward, so $h_m$ is a wall of $I_m$ and the omitted
leg has length $2b-2w_m-1$. Counting the last slot separately still
leaves at most $m$ runs after position one. This gives length
\begin{equation}\label{eq:short}
                     W-2\sum_{j<m} w_j.
\end{equation}
It settles the proposed extremizers and all final openings with
positive earlier width.

For the other cases we replace one crossing by a short move along a
single wall. The following estimate also handles fixed prefixes that
fail to alternate.

\begin{lemma}[Repeating a label]\label{lem:repeat}
In the construction of Proposition~\ref{prop:walk} choose $2\le r<m$
and give $h_r,h_{r+1}$ the same label, alternating at every other
transition. Either starting label is allowed if $w_1=1$.
Suppose the opposite wall at $r$ requires no contact under
Lemma~\ref{lem:turn}. Let $a,c$ be the distances of $h_r,h_{r+1}$
from the chosen wall in $I_r$. The resulting faithful template has length
\begin{equation}\label{eq:repeat}
             (2m-3)b+1-2\sum_{j\ne r}w_j+2\max(a,c).
\end{equation}
\end{lemma}
\begin{proof}
Both $a$ and $c$ belong to $\{0,1\}$. All required contacts
persist. Count the offsets over the \emph{new} walk, since
changing a label may also change the next leg. Each shared
height contributes one unit in total, and the terminal height
contributes one. This deducts $m$ units from the nominal
distances. In gap $r$ restore the two offsets $a,c$ and replace
the nominal width $D_r$ by the actual distance $|a-c|$. Including
the slots, the length is
\[
 m+(b+1-2w_1)+\sum_{j=2}^m D_j-m-D_r+a+c+|a-c|.
\]
Now $a+c+|a-c|=2\max(a,c)$ gives \eqref{eq:repeat}.

There are at most $m+1$ runs after position one. Indeed, legs $r-1$
and $r+1$ have opposite nominal directions. These legs, the two
slots between them and leg $r$ form at most four runs. If all five
pieces are nonempty, five runs would force the two outer directions
to agree. To include empty legs, insert a
formal sign in the nominal direction of each such leg. Assign the
remaining slots outside these five pieces to matching legs as
before. Deleting the formal signs cannot increase the run count.

Prefixes with at most $m$ runs satisfy the earlier estimate. A prefix
with $m+1$ runs has entered the final run. Its full ordinary sum has
magnitude at most $b-1$, since that run moves monotonically, starting at a
legal sum just before the run and ending at a terminal sum strictly inside $[-b,b]$. The latter holds
because $h_{m+1}$ is one unit inside a wall and $D_m\ge2$. After
omitting position one, \eqref{eq:round} now gives
\[
                 b/d+(m+1)(1-1/d)<b+1
\]
for $d\ge2$, as required.
\end{proof}

\subsection{Choosing the repeated label}
For a nonsingleton it suffices in \eqref{eq:repeat} to have
$\max(a,c)\le\sum_{j\ne r}w_j$, since the resulting length is at
most $W-1$. There are three remaining cases.

\stage{An internal opening and no final opening}
Use any opening $r\ge2$. Neither contact is required there. Keep
the original label at $h_r$. Both walls moved inward, giving $a=0$.
If $c=1$, the selected wall moves inward again from $r$ to $r+1$.
The other wall moves by only one, so $w_{r+1}\ge w_r\ge1$.

\stage{Only the first layer opens}
Take $r=2$. Both contacts could be required there only if
$(\lambda_3,\mu_3)=(0,1)$, another opening. Repeat the required
label, or either label if neither is required. This is possible
because $w_1=1$, which also pays for $\max(a,c)$.

\stage{A final opening after a fixed nonalternating prefix}
If an equal pair of prescribed bits starts at $r\ge2$, repeat there.
Neither contact at $r$ is required. Otherwise the first two bits
coincide. Repeat at $r=2$, low for two ones and high for two zeros.
This respects the initial label. The opposite contact is unnecessary
because the second bit is respectively one or zero on both paths.
Here $w_m=1$.

Every nonsingleton has an opening, so these cases and
\eqref{eq:short} exhaust them. Finally apply the same equal-pair
rule to any nonalternating singleton of length $m\ge3$, allowing
the equal pair to end at $m$. All widths vanish and
\eqref{eq:repeat} is at most $(2m-3)b+3<(2m-1)b+1$. This completes
the proof of Theorem~\ref{thm:sharp}.

\section{The minimum for a given corridor}\label{sec:one}

The alternating construction makes contacts even at layers where
neither boundary turns. For a shortest ordinary template we can
retain just the contacts forced by the turns. The order in which
two walls are visited may matter. We show that at most two partial
walks need to be kept, independently of the width of the strip.

\subsection{Removing unnecessary visits}

\begin{lemma}[Normal form]\label{lem:normal}
Suppose $b\ge m$ and $\calC$ is not the full cube. In each gap put
\[
             \ell'_j=\ell_j+1,\qquad u'_j=u_j-1.
\]
There is a shortest template for the ordinary test with slot one
at position one and with a monotone fixed walk in each gap. Write
$h_j$ for the fixed height at slot $j$ and $h_{m+1}$ for the final
height. These heights can be chosen with the following properties.
\begin{enumerate}
\item If just one turn is required at $j$, then $h_{j+1}$ is the
corresponding inner point $\ell'_j$ or $u'_j$.
\item If both are required, $(h_j,h_{j+1})$ is $(\ell'_j,u'_j)$ or
$(u'_j,\ell'_j)$.
\item If no turn is required at $m$, then $h_{m+1}=h_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
Start with any shortest ordinary template. At a required lower
turn, $\ell_{j-1}=\ell_j+1$. Thus the incoming height is at
least $\ell'_j$. By Lemma~\ref{lem:turn} the walk must reach $\ell'_j$
or go below it, so a unit-step walk visits $\ell'_j$ itself.
The upper statement follows by symmetry. Both inner points belong
to each adjacent interval, when defined, since $D_j\ge2$ and
each endpoint moves by one.

In each gap select one visit to each required inner point, in
chronological order. Coincident points can use the same visit.
A double turn requires $(\lambda_j,\mu_j)=(1,0)$, impossible at
$j=1$. Moreover $\lambda_j=1$ rules out a lower turn at $j-1$,
and $\mu_j=0$ rules out an upper turn there. Hence the first visit
in a double turn can be assigned to $h_j$ without conflicting
with any prescription from the preceding gap.

Set the new $h_1$ to zero and assign the selected visits as in
parts 1 and 2. Keep any other slot height at its original value
and apply part 3 at the end. The resulting heights occur in order
on the original fixed walk, starting at its origin and allowing a
repeated last point. Their total variation is at most the number
of fixed steps in that walk. Each height shared by two gaps lies
in both intervals, and $0\in I_1$. Interpolate monotonically in
each gap. This preserves every required contact and cannot increase
the length. Lemma~\ref{lem:turn} gives exactness.
\end{proof}

\subsection{Two endpoints suffice}

For a fixed cost function $f$ on the incoming heights, the cost
of reaching $x$ in a free gap is the one-dimensional distance
transform $\min_h(f(h)+|h-x|)$. Two scans evaluate it on the
whole interval \cite[Theorem~3.1]{fh}. Our intervals can have
$2b+1$ points. The normal form lets us avoid scanning them.

\begin{proof}[Proof of the algorithm in Theorem~\ref{thm:one}]
Use $m$ slots for the cube. For any other corridor group each
double turn with the free gap immediately preceding it. These
pairs are disjoint by Lemma~\ref{lem:normal}. Process the pairs
and the remaining gaps in order.

A record $(p,c)$ represents a partial walk ending at $p$ with
$c$ fixed signs. Start with $(0,0)$. At each group boundary every
record is feasible, and for \emph{every} partial walk in normal
form ending at $h$ at cost $C$ there is a record with
\begin{equation}\label{eq:dom}
                       c+|p-h|\le C .
\end{equation}
We impose only the rules of the groups already processed.
Whenever the next leg can end at $x$ from every incoming
height, the least cost of reaching $x$ is
\[
                   T(x)=\min_{(p,c)}(c+|p-x|).
\]
A straight leg from a minimizing record attains this cost,
and \eqref{eq:dom} gives $T(x)\le c+|p-h|+|h-x|\le C+|h-x|$.

\stage{One free gap $j$}
For $j<m$ let $J=I_j\cap I_{j+1}$. Project each $p$ to its
nearest point $q$ in $J$ and replace the record by
$(q,c+|p-q|)$. For every possible output $x\in J$ we have
\[
              c+|p-q|+|q-x|=c+|p-x|.
\]
Taking a minimizing old record at $x$ proves \eqref{eq:dom} for
the new records. A free terminal gap leaves the records unchanged.

\stage{One turn}
For the prescribed inner point $x$ keep just $(x,T(x))$.

\stage{A free gap followed by a double turn at $j$}
Put $a=\ell'_j$ and $z=u'_j$. Both belong to $I_{j-1}\cap I_j$.
The only two orders allowed by the normal form give the records
\[
             (z,T(a)+z-a),\qquad (a,T(z)+z-a).
\]
Here $T$ applies to the preceding free gap. This calculates the
least cost for each order, even when $a=z$, and proves the invariant.

There are at most two records at any stage. By feasibility
and \eqref{eq:dom}, the final minimum cost plus $m$ is
$o_b(\calC)$. Store a predecessor and one or two signed
differences per transition. Reading the boundaries, computing
the turns and tracing back the $m$ legs take $O(m)$ operations
and $O(m)$ words. Each leg costs at most $2b$, so
$O(\log(2+mb))$ bits per word suffice. Expanding a template
of length $n$ takes another $O(n)$ operations.
\end{proof}

\stage{Why retain both orders}
Require exactly one plus in the first two slots and at least
one plus in the last two. For $b\ge4$, the double
turn at gap two gives records $(\pm(b-1),3b-3)$. The final
turn requires $1-b$. The lower endpoint can stay put, while
the upper costs another $2b-2$. The optimal legs are
$(b-1,2-2b,0,0)$. Complementation reverses the preference.

\subsection{When a shortest walk is faithful}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:one}]
Assume $b\ge\max(m,2m-3)$. The cube is immediate. For a constant
singleton there is just one turn, in the last gap. The projections
preserve zero up to that gap, since $0\in I_j$ for all $j$.
Thus the algorithm gives $m$ slots followed by $b+m-1$ steps
opposite to the prescribed sign. The length $b+2m-1$ is at most
$2b+2$. If step two has $b+1$ terms then $b=2m-3$ and $m\ge3$,
so it sees both signs. All larger steps have at most $b$ terms.

For every other corridor take any shortest normal form and a
legal filling. After deleting position one we have $m$ legs
and $m-1$ slots. Let $r$ count the runs of this suffix. As
in Proposition~\ref{prop:walk}, prefixes with at most $b$ runs
are safe on every step $d\ge2$.

If $r=b+1$ and the last leg is nonempty, a prefix with $b+1$
runs has entered the final run. This run moves monotonically
from a legal sum to a strictly interior one by the terminal
rule. After its first step the ordinary sum is strictly inside
$[-b,b]$, so omitting position one leaves magnitude at most
$b$. By \eqref{eq:round} the sampled magnitude is at most
$b/d+(b+1)(1-1/d)<b+1$, as required.

Only $b=2m-3$ remains. Either $r=2m-1$, or $r=2m-2$ with
the last leg empty. Discard that empty leg in the second case.
Now each piece is nonempty and consecutive pieces have opposite
signs. All fixed legs therefore point the same way and have
total length $|h_{m+1}|$.

At a terminal turn the final height is an inner point, even
if the final leg is empty. Its magnitude is at most $b+m-2$,
since the only ways to reach magnitude $b+m-1$ at an inner
point require $L_m=m$ or $U_m=0$. These give the two constant
singletons. Without a terminal turn the last layer opens,
so $L_m\le m-1$ and $U_m\ge1$, and every point of $I_m$
satisfies the same bound. Consequently
\[
                  n=m+|h_{m+1}|\le b+2m-2=2b+1 .
\]
Every nonordinary row is now safe by length.
\end{proof}

\begin{example}\label{ex:tie}
The choice of minimizer matters. At $b=m=3$ both
\texttt{?+?+?+++} and \texttt{???+++++} attain the ordinary
minimum eight for $\{000\}$. The first fails on step two, and
the algorithm returns the second.

For $b=m=4$ and $\calC=\{1000\}$ the turns in gaps one and
four force the fixed height down to at most $-4$ and then
up to at least $5$. The cost in positions is at least $4+4+9=17$.
Both templates
\[
 \texttt{?{-}{-}{-}{-}?+?+?+++++++}\qquad\text{and}\qquad
 \texttt{?{-}{-}{-}{-}?++??+++++++}
\]
attain it. On $1000$ the first has even sum $-5$ at time ten.
In the second, steps two and three both have peak magnitude
three, and larger steps have at most four terms. Thus
$o_4(\calC)=s_4(\calC)=17$.
\end{example}

\clearpage
\section{Three slots when all rows can reject}\label{sec:threebits}

Only two nonconstant singletons maximize the ordinary cost,
yet all six have the same unrestricted cost. A restriction on
the order in which the even row can sample the slots gives both
lower bounds in Theorem~\ref{thm:three}.

\subsection{Upper bounds}

Write $y=101$, with signs $(+,-,+)$. For $\{y\}$ use the template
\begin{equation}\label{eq:threeword}
        \mathtt{???}\,(+-)^{b-1}\,+\,(-)^{b+1}
\end{equation}
of length $3b+3$. Among the first $b+1$ even positions only
slot two can be negative. It must be negative. The fixed sum
at the end is $-b$, so the ordinary row now forces the other
two slots to be positive. With $y$ installed, the ordinary sums
start at $1,0,1$, oscillate between one and two, and finish
with a descent to $1-b$. The even row rises from $-1$ to $b-1$
and then has at most $b+1$ negative terms. Step three has
$b+1$ terms, starting positive and ending negative. Every larger
step has at most $b$ terms. Complementation gives $\{010\}$.

For the other four nonconstant singletons, the construction
of Lemma~\ref{lem:repeat} gives the signed leg lengths
$(-b,1,2b-1)$ for $100$ and $(-b-1,0,2b-1)$ for $110$,
together with their negatives for the complementary words.
Each template has length $3b+3$. At $b=4$ we
improve the singleton upper bound to 14 by the following four
templates and their complements. Let $E=\{100,010,001\}$.
The last two columns follow by summing the indicated rows.
Every step $d\ge3$ has at most four terms.
\[
\begin{array}{cclc}
\toprule
 \text{Target}&\text{Template}&\text{After step one}&\text{After steps one and two}\\
\midrule
 000 & \texttt{???++++++} & \{000\} &\{000\}\\
 100 & \texttt{??-?-+-+++++++} & E &\{100\}\\
 010 & \texttt{-???-+-+++++++} & E &\{010\}\\
 110 & \texttt{+?+??-+-+-+-+-} & \{0,1\}^3\setminus\{111\} &\{110\}\\
\bottomrule
\end{array}
\]

The constant singletons have faithful realizations of length
$b+5$, using the three slots first as in Section~\ref{sec:one}.
This is strictly below the claimed maximum. By
Theorem~\ref{thm:sharp}, every nonsingleton has $u_b\le s_b\le3b+2$.
Equality with $3b+2$ is possible only for
$\{100,101\}$ and $\{010,011\}$. Thus it remains to prove the
lower bounds for precisely eight families.

\subsection{Two kinds of rejection}

Suppose that a shorter realization exists. We distinguish the
following two hypotheses, writing $y$ for a filling that must
be accepted.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Target & Choice of $y$ & Assumed length\\
\midrule
Nonconstant singleton & Its only member & $n\le T_b-1$\\
Alternating prefix, free last bit & Alternating member & $n\le 3b+1$\\
\bottomrule
\end{tabular}
\end{center}
In either case
\begin{equation}\label{eq:shortthree}
            n\le 3b+2,\qquad n\le13\quad\text{if } b=4.
\end{equation}
Only the ordinary and even rows can reject a filling. Let the
slots be at positions $p_1<p_2<p_3$. Consider all swaps of two
unlike slots of $y$, adjacent or not, and all flips of one slot,
\emph{except} the flip of the last slot in the second case.
Every change considered gives an undesired filling.

A \emph{witness} is a prefix of a row rejecting one of these changes.
It is positive or negative according as its sum on the changed
filling exceeds $b$ or is below $-b$. All sums in the argument
below are evaluated on the original filling $y$. A positive
witness has sum at least $b-1$ on $y$ and samples a changed
negative slot. A negative witness has the reversed properties.
Indeed, a change affects a prefix by at most two, and a swap must
be sampled at exactly one of its two slots. Any witness needs at
least $b+1$ terms.

There is an even witness. Otherwise, for an alternating $y$,
Lemma~\ref{lem:swap} and its sign reversal give $n\ge5b+1$ for
a singleton, or at least $3b+1$ positions \emph{before} slot
three for a free last bit. For a nonalternating $y$ let the
first run have $j$ slots, $j=1$ or $2$. An ordinary witness
for the swap across the sign change includes $j$ slots opposed
to its direction, so takes at least $b-1+2j$ positions. The
ordinary witness for the last flip is in the opposite direction,
and the displacement to it includes $3-j$ slots opposing the
displacement. Its additional cost is at least $2b-2+2(3-j)$.
The two costs sum to $3b+3$.

All even witnesses have the same direction. The first takes
at least $b+1$ terms and a change of direction at least
$2b-2$ further terms, whereas $\floor{n/2}<3b-1$. Complement
all signs if necessary. Both classes of targets are closed
under this operation, so from now on every even witness is
positive.

\begin{lemma}\label{lem:opposite}
Fix an even witness ending at $2k$. Write $q$ for the number
of negative signs among the first $k$ even positions. Let $t$
be the time of any negative ordinary witness.
\begin{enumerate}
\item If $t\le 2k$, all $q$ negatives have appeared by $t$ and
there is no positive odd sign through $t$.
\item If $t>2k$, let $r$ count positive signs through $t$
outside the first $k$ even positions. Then
\[
         t\ge 3b-3+2(q+r),\qquad q+r\le2 .
\]
In particular, $r\ge1$ implies $q=r=1$ and $t\ge3b+1$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $q\ge1$ and $k-2q\ge b-1$. Thus
\[
             2q\le\floor{n/2}-b+1<b
\]
for $b\ge5$. For $b=3,4$ the middle expression is at most
three by \eqref{eq:shortthree}, so $2q\le2<b$ in these cases too.
If $t\le2k$, let $a$ count the negative even signs and $c$ the
positive odd signs through $t$. The negative of the ordinary sum is
$(t\bmod 2)+2a-2c$. If $a<q$ or $c>0$, this is at most
$2q-1<b-1$. If $t>2k$, exactly $k-q+r$ positive signs have
appeared, giving
\[
  3b+2\ge t\ge b-1+2(k-q+r)\ge 3b-3+2(q+r).
\]
Use integrality for the last assertion.
\end{proof}

\begin{corollary}[Order of sampled slots]\label{cor:order}
A negative slot sampled by an even witness precedes every
positive slot at an even position.
\end{corollary}
\begin{proof}
Swap such a negative slot with an earlier even positive slot.
No even prefix can sample the former without the latter, so
this swap needs a negative ordinary witness between the slots.
A negative even sign of the given witness is still to come,
contrary to Lemma~\ref{lem:opposite}(1).
\end{proof}

\subsection{Eliminating the remaining orders}

\stage{A positive slot lies at an odd position}
We first find a negative ordinary witness at a time $t$ that
includes every positive slot. Flip the last positive slot.
An even witness is impossible for this flip. The only exception
to the availability of the flip is the family with free last
bit and $y=101$. In that case every even witness must sample
slot two, the only negative slot. Slot one is odd by
Corollary~\ref{cor:order}. Flipping slot one gives a negative
ordinary witness which, by both parts of Lemma~\ref{lem:opposite},
occurs at time at least $3b+1$. Since $n\le3b+1$ in this case,
it includes all slots.

Compare this $t$ with \emph{each} even witness. The odd
positive slot rules out part~1 of the lemma and contributes to
$r$ in part~2. Thus $t>2k$ and $q=r=1$ for every such witness.
The even prefixes are nested, so they all contain the same
unique negative even position $N$. It must be a slot. There
is just one odd positive slot $P$, and every even positive slot
belongs to every even witness.

If there were an even positive slot $R$, then $N<R$ by
Corollary~\ref{cor:order}. No even witness can see just one of
$N,R$. Their swap would require a positive ordinary witness
between them. Up to any time in $[N,R)$ there is at least one
negative even sign and at most one positive odd sign. The
ordinary sum is therefore at most zero. This proves that $P$
is the only positive slot.

Write $N'$ for the remaining negative slot. No even witness
samples $N'$, so swapping $N'$ and $P$ requires an ordinary
witness. If $N'<P$, this must be positive before $P$, impossible
since every odd position before $P$ is negative. If $P<N'$,
the required negative witness includes the odd positive slot $P$,
so its time is at least $3b+1$ by Lemma~\ref{lem:opposite}.
There is no room for $N'$ in the free-last-bit case. For a
singleton at most one position remains. Flipping $N'$ requires
a positive ordinary witness at or after $N'$, which cannot
be reached in one step.

\stage{Every positive slot lies at an even position}
Since an even witness samples a negative slot, the order
constraint forces the first slot to be negative. There are
three possibilities.

\smallskip\noindent
\emph{The order $-++$.} This is a singleton. The final flip
needs a negative ordinary witness. An ordinary witness for
swapping slots one and two would be positive before slot two. The descent
to the final witness contains both positive slots, giving
$n\ge(b+1)+(2b-2)+4=3b+3$. An even witness for that swap must
also end before slot two, since slot two is even. Both positive
slots then contribute to $r$ for the final witness, contrary
to $q+r\le2$.

\smallskip\noindent
\emph{The order $--+$.} This too is a singleton. An ordinary
witness for swapping slots two and three would be positive
and include two negatives, costing at least $b+3$ positions.
Reaching the negative ordinary witness for the final flip
would cost another $2b$. Thus an even witness samples slot two
before slot three. For the final flip we have $q=r=1$, with
slot two counted in $q$ and slot three in $r$. Slot one must
be odd, and all odd signs before slot three are negative.
The swap of slots one and three now requires a positive
ordinary witness before slot three, an impossibility.

\smallskip\noindent
\emph{The order $-+-$.} Slot three cannot be sampled by an even
witness, by Corollary~\ref{cor:order}. Thus the swap of slots
two and three needs a negative ordinary witness before slot
three. If the swap of slots one and two has an ordinary witness too,
Lemma~\ref{lem:swap} with signs reversed puts the second
witness at time at least $3b+1$. Otherwise an even witness for
the first swap ends before slot two, so slot two contributes
to $r$ for the second witness. Lemma~\ref{lem:opposite} gives
the same lower bound on its time. As above, either there is
no room for slot three, or its flip requires a positive ordinary
witness with at most one step left.

This exhausts the orders and proves Theorem~\ref{thm:three}.

\clearpage
\section{What the positions alone force}\label{sec:spacing}

For the cube with $m=b$, the two extreme ordinary sums immediately
after the last slot must be $-b$ and $b$. No further sign is possible.
The fixed signs sum to zero, so the last position has the parity of
$m$. For even $m$ it cannot be the last of $m$ distinct primes.
Together with the cube obstruction in Section~\ref{sec:free}, this
proves necessity of admissibility.

In dimension one, $H_1(1)=4$ and $H_b(1)=b+1$ for $b\ge2$.
A singleton requires length at least $b+1$. Use slot three, realizing
the cube by $\mathtt{+-?}$ and, for $b\ge2$, a singleton by $b$ fixed
signs opposite to the desired sign in a word of length $b+1$. At
$b=1$ the cube forces slot three if the budget is three. The first
two signs must then cancel for any feasible filling, so neither
singleton can be distinguished. For budget four and desired sign $s$,
the word $(-s,s,?,-s)$ works.

\subsection{Exact spacing for the ordinary test}

Fix an admissible pair with $m\ge2$ and odd positions
$p_1<\cdots<p_m$. Put $\delta=b\bmod 2$ and define
\[
 T(p_1)=\min\{t\ge\max(p_1,b+1):t\equiv b-1\pmod 2\}.
\]
In the next proposition we impose only the ordinary test. No bound
on any other row is included in its conclusion.

\begin{proposition}\label{prop:space}
Every corridor is the exact set of fillings passing the ordinary
test on these positions with length at most $N$ if and only if
\begin{equation}\label{eq:space}
 \begin{split}
 p_2&>T(p_1),\qquad p_{j+1}-p_j\ge 2b\quad(2\le j<m),\\
 N&\ge p_m+2b-2+\delta .
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
\stage{Necessity}
For the alternating singleton starting positive, the argument of
Lemma~\ref{lem:swap} forces a sum at most $-b+1$ in gap one.
At slot one it is at least $-b+1$, since the slot is positive.
Thus the first contact is exactly $-b+1$. Its time is at least $b+1$
because the prefix includes a positive sign, and has parity $b-1$.
This proves the first inequality.

For each $2\le j\le m$, prescribe zeros through slot $j-2$, exactly
one plus in the next two slots, and an unrestricted suffix. This is
a corridor. The two legal orders of the pair give the same sums
in gap $j$. To force an upper contact there, compare $++$ with $+-$.
If $j<m$, give the former a minus in the next slot and the latter a
plus, then use identical suffixes. The ordinary sums differ only in
gap $j$. The case $j=m$ needs no compensating sign. Comparing $--$
with $-+$ similarly forces a lower contact on the same walk.

At $p_j$ the common sum lies in $[-b+1,b-1]$, since the two sums
just before the slot are one unit above and below it. The walk must
therefore visit both $-b+1$ and $b-1$. Their parity requires at least
$\delta$ fixed signs after the odd slot before the first visit. The
crossing costs a further $2b-2$ steps. If there is a next slot its
distance from $p_j$ is even and at least $\delta+2b-1$, hence at least
$2b$. For the last slot we obtain the terminal allowance in
\eqref{eq:space}.

\stage{Sufficiency}
For the cube, alternate the fixed signs in their own order and stop
at $p_m$. The fixed sum lies in $\{0,1\}$ and vanishes at the end
if $m=b$, since $p_m$ and $m$ are then odd. For a noncube we have $D_j\ge2$ throughout.
The construction below applies whenever this width condition holds,
including the cube when $b>m$.

Label $h_2,\ldots,h_m$ as in Proposition~\ref{prop:walk}. For
$2\le j\le m$ use the least (low) or greatest (high) integer in
$I_{j-1}\cap I_j$ of parity $1-j$. This parity is forced by the
$p_j-j$ preceding fixed signs. The intersection contains at least
two consecutive integers, since both widths are at least two and
corresponding endpoints differ by one. The inward offset of $h_j$
in either interval is zero, one or two.

For $2\le j<m$ go from $h_j$ to the point one unit inside its
assigned wall of $I_j$, cross to the point one unit inside the
opposite wall and go to $h_{j+1}$. Each leg is monotone. The two
offsets in $I_j$ have opposite parity, since the heights have
opposite parity and the walls have equal parity. Exactly one outer
leg has length one and the other is empty. The crossing has length
$D_j-2$, possibly zero. This uses $D_j-1\le2b-1$ fixed steps.
The remaining $p_{j+1}-p_j-D_j$ positions are nonnegative and even
in number. Fill them with two-step returns inside $I_j$.

For the initial segment let $t$ be the last integer of parity $b-1$
before $p_2$, so $t\ge T(p_1)$. At time $t$ prescribe the point one
unit inside the assigned wall of $I_1$. Its magnitude is $b$ for a
forced bit and $b-2$ for a free bit. There are $t-1\ge b$ fixed
positions through time $t$, with the correct parity. In fixed-sign
order use returns to zero followed by a monotone walk to the target.
The intersection $[-b,b]\cap I_1$ contains this walk and permits the
returns, so slot one can interrupt it anywhere prescribed. If $b$
is odd then $t=p_2-1$ and the target is $h_2$ by parity. If $b$ is
even then $t=p_2-2$ and one step reaches $h_2$.

In gap $m$ visit the two inside points in the same order and stop
at the second. The first short leg has length $\delta$, by comparing
$1-m$ with the wall parity $b+m$. This costs at most
$2b-2+\delta$ positions after $p_m$. The required contacts in every
gap give exactness by Lemma~\ref{lem:turn}.
\end{proof}

\subsection{The least budget allowed by primes}

There are only finitely many corridors. For a common realization,
take a template attaining the maximum length $N$. Its first slot
forces $(b+1)p_1>N$ for the whole list. Moreover
$N\ge(2m-1)b+1$ by Theorem~\ref{thm:sharp}, since every template on
eligible primes is faithful. Hence $p_1>N/(b+1)>2$ for admissible
$m\ge2$. All positions are odd. Write $P(x)$ for the smallest prime
strictly greater than $x$. Starting at $R_0=(2m-1)b+1$, compute at
a trial budget $R$ the list
\begin{equation}\label{eq:greedy}
 \begin{split}
 p_1&=P(R/(b+1)),\quad p_2=P(T(p_1)),\\
 p_{j+1}&=P(p_j+2b-1)\qquad(2\le j<m).
 \end{split}
\end{equation}
Set $F(R)=p_m+2b-2+\delta$, and iterate
\[
              R_{i+1}=\max\{R_i,F(R_i)\}.
\]
Denote its stationary value by $\Nstar(b,m)$.

\begin{lemma}\label{lem:least}
The iteration terminates and gives the least integer $R\ge R_0$
for which eligible primes at budget $R$ satisfy \eqref{eq:space}.
In particular $H_b(m)\ge\Nstar(b,m)$.
\end{lemma}
\begin{proof}
For fixed $R$ the list \eqref{eq:greedy} is componentwise least
among lists meeting eligibility and the first two spacing conditions.
Every entry is nondecreasing in $R$. Thus any $R\ge R_0$ with
$F(R)\le R$ bounds all iterates from above. Such an $R$ exists.
The prime number theorem \cite[Theorem~1]{rosser} implies $P(x)\sim x$ by comparing $\pi(x)$
and $\pi((1+\eps)x)$ for each fixed $\eps>0$. For fixed $b,m$ this
gives $p_j\sim R/(b+1)$ at each layer as $R\to\infty$, so eventually
$F(R)<R$. A bounded nondecreasing sequence of integers stabilizes.
At stationarity the list meets every condition. Finally the actual
maximum length of any common realization is feasible for this
spacing problem by Proposition~\ref{prop:space}.
\end{proof}

\section{Attaining the spacing bound}\label{sec:finite}

\subsection{Controlling the number of runs}

\begin{lemma}\label{lem:runs}
Assume $b>m\ge2$. If the odd positions satisfy \eqref{eq:space} and
\begin{equation}\label{eq:runs}
            2m+6+\frac{p_m-1}{2(b-m)}< b+1,
\end{equation}
then every corridor has a faithful realization at those positions
within the same budget.
\end{lemma}
\begin{proof}
Use the interval construction of Proposition~\ref{prop:space}, even
for the cube. We change only the padding. Write $Q=2(b-m)$.
Whenever there are $Q$ steps of room in one direction, spend any
even number $P$ of steps on trips out and back, going $Q$ steps
out except possibly on the last trip. This uses at most
$2\ceil{P/(2Q)}\le2+P/Q$ runs.

In positions $1,\ldots,p_2-1$ first go monotonically to the prescribed
target in fixed-sign order, then insert the trips there. The distance
to the opposite endpoint of $[-b,b]\cap I_1$ is $2b-1$ for a forced
bit and $2b-3$ for a free bit, both at least $Q$. Restoring the first
slot interrupts the fixed walk at a cost of at most two runs. Allow
one more for the possible last step to $h_2$. This bounds the initial
part by $6+(p_2-1)/Q$ runs.

Consider the fixed signs strictly between slots $j,j+1$ with
$2\le j<m$. Put $g_j=p_{j+1}-p_j$ and $P=g_j-D_j$. The main
crossing has length $D_j-2\ge Q$, since $w_j\le m-1$. There is one
short step, before or after the crossing. Count the runs in this
block and add a charge of one for each end whose sign opposes the
crossing. We claim that the resulting count is at most $2+g_j/Q$.

If $P=0$ there are at most two runs and one charge. For $P>0$, when
the short step agrees with the crossing, insert the trips at the
first inside contact towards the opposite wall. The short step
merges with either the first trip or the crossing. If the short
step is opposed and comes first, start the trips at $h_j$ in the
crossing direction, before the short step. There are $D_j-2$ steps
of room because $h_j$ is two units inside its wall. The last return
merges with the short step. If the opposed step comes last, reverse
the construction, making the trips after it from $h_{j+1}$ towards
the starting wall. In all three padded cases the end signs agree
with the crossing. The count is at most
\[
        1+2\ceil{P/(2Q)}\le3+P/Q\le2+g_j/Q,
\]
as $D_j\ge Q$.

Successive crossings have opposite directions. A slot between two
such blocks matches at least one adjacent sign unless at least one
end has incurred a charge. Each charge can be needed at only one
junction. Allow one run for slot two and three for the final slot,
its possible short step and its crossing. When $m=2$ this counts a
slot twice, which is harmless. The total is at most
\[
 6+\frac{p_2-1}{Q}
  +\sum_{j=2}^{m-1}\left(2+\frac{g_j}{Q}\right)+1+3
  =2m+6+\frac{p_m-1}{Q}.
\]
By \eqref{eq:runs} and integrality there are
at most $b$. Every ordinary prefix is safe, so \eqref{eq:round}
gives $b/d+b(1-1/d)=b$ on every row.
\end{proof}

\begin{proposition}\label{prop:sparse}
For $m\ge2$ and $b\ge7m$ we have
$H_b(m)=\Nstar(b,m)\le(8m-7)b$.
\end{proposition}
\begin{proof}
Put $X=(8m-9)b$. Then $b\ge14$ and $98\le X<4b^2$. By
Rosser and Schoenfeld \cite[Corollary~1, (3.5)--(3.6)]{rosser},
\[
 \pi(X)>\frac{X}{2\log(2b)},\qquad
 \pi(5b/2)<\frac{1.26\cdot 5b}{2\log(5b/2)}
             <\frac{3.5b}{\log(2b)}.
\]
Here and below logarithms are natural. Thus $(5b/2,X]$ contains
more than $4(m-2)b/\log(2b)$ primes. Take the least remaining
prime and delete it and the next $2b-1$ integers. By the
Brun--Titchmarsh inequality \cite[Theorem~2, (1.12)]{montgomery},
each interval of length $2b$ removes at most $4b/\log(2b)$ primes.
We can select $m-1$ primes in this way for slots two through $m$.
For slot one, apply \cite[Corollary~3, (3.9)]{rosser} at
$\floor{8b/7}$ to obtain a prime in $(8b/7,16b/7)$. Its $T$ is at
most $16b/7+1<5b/2$. All positions are eligible at budget $X+2b$
since $(8m-7)b<8b(b+1)/7$. This list satisfies \eqref{eq:space},
so $\Nstar(b,m)\le X+2b$.

Return to the greedy list at $\Nstar(b,m)$. Now $p_m-1\le X+1$ by
the terminal allowance. Hence
\[
 2m+6+\frac{p_m-1}{2(b-m)}
 \le\frac{2b}{7}+6+\frac{8b^2/7-9b+1}{12b/7}
 =\frac{20b}{21}+\frac34+\frac7{12b}<b+1.
\]
Lemma~\ref{lem:runs} attains the lower bound.
\end{proof}

For fixed $m\ge2$ and $\eps>0$ try $R=\ceil{(2m-1+\eps)b}$.
Here $p_1$ stays bounded, so $T=b+1$ for all large $b$.
The prime number theorem gives $p_2=b+o(b)$ and inductively
$p_j=(2j-3)b+o(b)$ for $2\le j\le m$. Thus $F(R)\le R$ eventually.
Proposition~\ref{prop:sparse} and the initial lower bound give
$H_b(m)=(2m-1)b+o(b)$.

\subsection{Finite verification}

\begin{proposition}\label{prop:finite}
For admissible $m\ge2$ with $m\le10$ or $b\le12$ we have
$H_b(m)=\Nstar(b,m)$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
It remains to consider $b<7m$. Table~\ref{tab:cases} partitions
the resulting 321 pairs. In each case we use the greedy list at
$\Nstar(b,m)$. For 127 pairs the exact integer test
\[
          b>m,\qquad p_m-1<2(b-m)(b-2m-5)
\]
verifies \eqref{eq:runs}. For the other 194 pairs we construct
one template per ordered pair of noncrossing paths.

\begin{table}[htbp]
\centering\small
\setlength{\abovecaptionskip}{3pt}
\setlength{\belowcaptionskip}{7pt}
\caption{Verification by dimension. The middle columns give inclusive
ranges of $b$. Template counts refer to the construction range only.}\label{tab:cases}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$& Construction & Lemma~\ref{lem:runs} & Families per pair & Templates\\
\midrule
2&3--10&11--13&10&80\\
3&3--14&15--20&35&420\\
4&5--19&20--27&126&1\,890\\
5&5--24&25--34&462&9\,240\\
6&7--30&31--41&1\,716&41\,184\\
7&7--35&36--48&6\,435&186\,615\\
8&9--40&41--55&24\,310&777\,920\\
9&9--33&34--62&92\,378&2\,309\,450\\
10&11--37&38--69&352\,716&9\,523\,332\\
11&11--12&\multicolumn{1}{c}{---}&1\,352\,078&2\,704\,156\\
\midrule
&194 pairs&127 pairs&&15\,554\,287\\
\bottomrule
\end{tabular}
\end{table}

To count the families, follow the difference $U_j-L_j$. A step
can be up, down or level in two colors. The number of unrestricted
walks ending at $k$ is $[z^k](z+2+z^{-1})^m=\binom{2m}{m+k}$.
Reflecting through the first visit to $-1$ gives a bijection from
bad walks ending at $k\ge0$ to unrestricted walks from $-2$ to $k$,
preserving the colors. Subtracting $\binom{2m}{m+k+2}$ and summing
over $k\ge0$ gives $\binom{2m+1}{m}$. The bounds are canonical, so
no two ordered pairs represent the same family.

The generator works backwards in position, fixed sum and the subset
of contacts still required in the current gap. It then tries forward
steps that admit an ordinary continuation, favoring small sums on
the other rows. Its choices are deterministic. The proof uses
only the resulting triples of lower path, upper path and template.
A separate verifier checks them as follows.

\begin{enumerate}
\item The driver independently scans every integer budget from $R_0$
until it finds feasible spacing. The checker verifies primality, strict
eligibility at that budget, the exact slot positions and the length.
It enumerates the path pairs in prescribed order by extending the
two paths one bit at a time, forbidding a negative difference. It
requires exactly one matching triple at each leaf and no trailing data.
\item The checker verifies the two extreme ordinary fillings at every
prefix and the contacts of Lemma~\ref{lem:turn}. Independently, it
intersects the count intervals from $-b\le H+2X_j-j\le b$ in each
gap. It propagates intervals forward by intersecting with
$[a_{j-1},c_{j-1}+1]$ and backwards with $[a_{j+1}-1,c_{j+1}]$,
where $[a_i,c_i]$ denotes a count interval. We start with
$[0,i]$ at each layer before imposing the ordinary inequalities. These updates
are exact because both the image and preimage of an integer interval
under a zero-or-one increment are integer intervals. The resulting
endpoints must equal $L_j,U_j$ throughout.
\item With the upper path installed, the checker sums every prefix
of every row of step $d\ge2$. Any such row that can change has at
most $b$ terms by eligibility. Thus this single filling suffices for
the entire family.
\end{enumerate}

All $15\,554\,287$ templates pass, with $33\,692\,548\,962$
nonordinary prefix tests. The ancillary programs reproduce the
streams without storing them. Together with Lemma~\ref{lem:least}
this proves the claim.
\end{proof}

For instance, at $b=m=3$ the recurrence gives $(5,7,13)$ and
$\Nstar=18$. On this list the family of Example~\ref{ex:three} has
the template \texttt{+{-}{-}{-}?{-}?+++++?}. Appending five minus
signs forces the final slot to be positive and realizes the alternating
singleton. The computation verifies all 35 families on this same list.

\subsection{A decrease in the optimum}

For fixed $m\ge2$ put $q_m=P(8m-8)$ and $B_m=\max(7m,q_m-1)$.
For $b\ge7m$, Proposition~\ref{prop:sparse} implies
$\Nstar/(b+1)<8m-7$, hence $p_1\le q_m$ at the fixed point.
For $b\ge B_m$ this gives $T=b+1$. The subsequent greedy primes are
then nondecreasing in $b$, while $2b-2+\delta$ increases strictly.
Since $F$ is nondecreasing in the trial budget, stationarity gives
$\Nstar=\max\{R_0,F(\Nstar)\}$. Both entries now increase strictly
with $b$.

For $m=2,\ldots,10$ the cutoffs are respectively
$14,21,28,36,42,52,58,66,72$. Direct evaluation of the 330 adjacent
comparisons up to these cutoffs gives one decrease and no ties.
The two critical lists are
\[
\begin{array}{ccl}
 b&\text{iterates}&\text{prime positions}\\
 \hline
 14&267,295,307&23,29,59,89,127,157,191,223,251,281\\
 15&286,300&19,23,53,83,113,149,179,211,241,271 .
\end{array}
\]
At $b=14$, starting at $19$ already forces length at least $295$,
but $15\cdot19=285$. Advancing to $23$ pushes the last slot to
$281$. At $b=15$, the earlier start at $19$ is eligible because
$16\cdot19=304>300$. The last slot moves ten places to the left and
the terminal allowance grows by only three. This proves the last
assertion of Theorem~\ref{thm:common} and completes its proof.

\section{A common list for large bounds}\label{sec:large}

We prove Theorem~\ref{thm:large}. Assume $(b,m)$ is admissible and
$b\ge B_0=100\,000$. The one-slot case follows from
Section~\ref{sec:spacing}. If $2\le m\le b/7$, apply
Proposition~\ref{prop:sparse}. Its bound $(8m-7)b$ suffices,
and the sieve, budget iteration and excursions in that proof
take polynomial time in $b$. We may therefore suppose
\[
                    b/7<m\le b.
\]
In this range the last intervals may be too narrow for the run
count of Lemma~\ref{lem:runs}. We put a short walk visiting
both walls in each gap and fill the remaining positions by
excursions. Choosing primes with a small weighted sum of gaps
limits the variance of the excursions in the narrow intervals.

Let $M$ be the least odd integer at least $m$. Admissibility gives
$M\le b$. If $M>m$, repeat $L_m,U_m$ at the extra layer. Each
legal filling extends by a zero, and an illegal old prefix stays
illegal. After realizing the extended corridor fix the extra slot
to minus. Thus a list chosen for $M$ gives a list for $m$ by
retaining its first $m$ positions.

\subsection{Choosing the same primes for every corridor}

Put $X=160bM$ and $G=10b+4$. For $1\le j<M$ define
\[
 k_j=\max(1,b-j-1),\qquad
 c(k)=\begin{cases}1&k=1,\\
 (4\floor{k/2})^{-1}&k\ge2.
 \end{cases}
\]
These weights reflect the variance cost per position of padding
at capacity $k$.

\begin{lemma}\label{lem:primes}
There are primes $X/16<p_1<\cdots<p_M\le X$, all congruent to
one modulo four, with $g_j=p_{j+1}-p_j\ge G$ and
\begin{equation}\label{eq:weight}
         \sum_{j<M}c(k_j)g_j\le 75b(5/2+\tfrac12\log b).
\end{equation}
\end{lemma}
\begin{proof}
Write $\theta(y;4,1)=\sum_{p\le y,\ p\equiv1\bmod 4}\log p$, over primes.
Since $X/16=10bM>10b^2/7>8\cdot10^9$, the bound of Bennett, Martin,
O'Bryant and Rechnitzer \cite[Theorem~1.2, (1.10)--(1.12)]{bmor}
applies throughout $y\ge X/16$. For modulus four the stated constant
is at most $1/840$. We use the weaker estimate
\[
                 |\theta(y;4,1)-y/2|<y/(160\log y).
\]
Thus $\theta(X;4,1)-\theta(X/16;4,1)$ exceeds
\[
 X\left(\frac{15}{32}-\frac{1}{160\log X}
        -\frac{1}{2560\log(X/16)}\right)>\frac{5X}{11},
\]
where even replacing both logarithms by one suffices. There are
more than $5X/(11\log X)$ candidate primes.

Select the least remaining prime $p$ and delete all candidates in
$(p-1,p-1+G]$. Apply the
Brun--Titchmarsh inequality of Montgomery and Vaughan
\cite[Theorem~2, (1.10)]{montgomery} with
$x=p-1$, $y=G$, $k=4$ and $l=1$. Since $G>4$ and $\varphi(4)=2$,
each choice removes fewer than $G/\log(G/4)$ candidates.
We have $G\le10.1b$ and
\[
        \log X\le\log(160b^2)<2.3\log(5b/2).
\]
The latter follows from $(160B_0^2)^{10}<(5B_0/2)^{23}$ and the
larger power of $b$ on the right. Since
$3(11/5)(10.1)(2.3)<160$, there are enough candidates for $3M$
selections.

Among the $2M$ windows of $M$ successive selected primes starting
at indices $1,\ldots,2M$, minimize the left side of \eqref{eq:weight}.
For each fixed $j$, the $j$th gaps in those windows are gaps with
distinct indices and have total length at most $15X/16$. The value
$k_j=1$ occurs at most twice and each larger value at most once.
Grouping $2a$ and $2a+1$ gives
\[
 \sum_{j<M}c(k_j)\le2+\frac12\sum_{a\le b/2}\frac1a
 \le \frac52+\frac12\log b .
\]
Average over the windows and use $(15X/16)/(2M)=75b$.
\end{proof}

We will use at most $X+4b$ positions. Since $(b+1)X/16>X+4b$,
each prime is eligible. In particular all rows $2\le d\le n/(b+1)$
avoid the slots. There are fewer than $164b$ such rows.

\subsection{Assembling the ordinary walk}

The fixed-sign interval $I_j$ contains $[-(b-j),b-j]$.
Take $h_j=0$ at odd slots, including the last, and let the $h_j$
at even slots be independent fair signs. We maintain the fixed sum
$h_j$ immediately before slot $j$. In each nonfinal gap place
\[
                   (?, -v,-v,v),\qquad v=h_j-h_{j+1},
\]
at positions $p_j,\ldots,p_j+3$. We call these four positions a
quartet. Omitting the slot, the successive heights after its three
fixed signs are $h_{j+1},h_{j+1}-v,h_{j+1}$. Their magnitudes are
at most two for odd $j$ and one for even $j$. An odd $j<M$ satisfies
$j\le b-2$, so the quartet stays in $I_j$.

The \emph{main walk} in gap $j<M$ starts at $h_{j+1}$, goes to the
farther endpoint of $I_j$ (upwards on a tie), crosses to the other
endpoint and returns to its start, using monotone legs. For distances
$A\ge B$ to the endpoints, its leg lengths are $A,A+B,B$. Its length
$2D_j=2(A+B)$ is divisible by four and at most $4b$.
After the quartet put $2t_j$ padding signs, then the main walk, then
padding to the end of the gap. The shifts $t_j$ are independent and
uniform on $\{0,\ldots,3b-1\}$. There is room since
\[
                     4+2(3b-1)+4b\le G .
\]
After slot $M$ put just the main walk in $I_M$ from zero and stop.
This walk may be empty. In particular $n=p_M+2D_M\le X+4b$.

Both padding lengths within a gap are even and congruent modulo
four, since $4\mid g_j$. When both are two modulo four, place a pair
$(r,-r)$ immediately before the walk and $(-r,r)$ immediately after,
using the same fresh fair sign $r$. All remaining stretches, including
the $p_1-1$ initial positions, have length divisible by four. Use
capacity $b$ initially and $k_j$ in gap $j$. Fill each stretch by
the following rule with independent fresh fair signs $r$.
\begin{itemize}
\item If $k\ge2$, put $K=2\floor{k/2}$. With $s$ positions left,
use $u=\min(K,s/2)$ copies of $r$ followed by $u$ copies of $-r$,
and repeat until the stretch is filled. Each $u$ is even.
\item If $k=1$, use blocks $(r,-r,-r,r)$.
\end{itemize}
All blocks and optional pairs return to their starting height.
The inequality $|h_{j+1}|+k_j\le b-j$ holds even at $j=b-1$,
where $h_{j+1}=0$. Thus the ordinary walk obeys \eqref{eq:interval},
and each main walk visits both endpoints. This proves exactness on
the ordinary row for every choice of the random variables.

\subsection{Step two and incomplete pieces}

\begin{lemma}\label{lem:even}
Every choice above satisfies the bound on step two. For $d\ge3$
a completed main walk contributes at most two in magnitude, and a
partial main walk, padding block, quartet or pair contributes at most
$2b/d+3$ in magnitude.
\end{lemma}
\begin{proof}
The even positions in each slot quartet cancel, as do those of each
padding block. Their partial sums have magnitude at most $b$ from
zero. The optional pairs cancel each other on step two, leaving an
offset of magnitude one during the intervening walk.

A nonfinal main walk begins at an odd position. In the direction of
its first leg, its even-position sums at the three successive ends
are
\[
       \floor{A/2},\qquad
       \floor{A/2}-(A+B)/2=-\ceil{B/2},\qquad 0.
\]
Here $B\le b$ and $A\le2b-1$ because $I_j\subset[-b-j,b+j]$,
$|h_{j+1}|\le1$, and $h_{j+1}=0$ if $j=b-1$. The extrema therefore
leave room for the offset. The final walk begins at an even position
with no offset, so its corresponding sums are $\ceil{A/2}$,
$-\floor{B/2}$ and zero, with both distances at most $2b$.

For $d\ge3$ a full main walk has ordinary sum zero and at most three
runs. Its sampled magnitude is strictly less than three by
\eqref{eq:round}, hence at most two. A partial walk has displacement
at most $2b$ and at most three runs. The same bounds hold for a
padding block. The other pieces have at most four positions and
are immediate for $d\ge3$.
\end{proof}

\subsection{Three successive choices}\label{sec:three}

Fix a corridor. We choose first the heights, then the shifts, then
the padding signs. At each stage every estimate is uniform over the
choices already fixed. It suffices that the failure probability at
each separate stage be less than one.

We recall the bounded-variable estimate of Hoeffding \cite{hoeffding}
in the form used here. For independent $Y_i\in[-a,a]$,
\begin{equation}\label{eq:tail}
 \Pr\left(\left|\sum_{i=1}^N(Y_i-\E Y_i)\right|>z\right)
 \le 2\exp(-z^2/(2Na^2))\qquad (z>0).
\end{equation}
Indeed, the second derivative of the log moment generating function
of a centered summand is its variance under exponential tilting.
The original variable still lies in $[-a,a]$ under tilting,
so its variance is at most $a^2$, unchanged by centering. Integrating twice and multiplying
the resulting bounds gives $\exp(Na^2t^2/2)$ at $t$. Apply the
exponential Markov bound at $t=z/(Na^2)$ to both signs.

\stage{Heights}
Consider $3\le d\le n/(b+1)$ and any initial segment of the
completed slot quartets. Group consecutive quartets in pairs starting
from the first. The two in a pair depend linearly on a single even
height, and an unpaired last quartet uses a fresh height. A relevant row
misses the slot, and the other three positions in a quartet are
consecutive. Thus a step $d\ge3$ samples at most one of them.
Each group has mean zero and magnitude at most two. The groups
are independent, numbering at most $(M-1)/2\le b/2$.
Apply \eqref{eq:tail} with $z=b/28$. Taking at most $M$ tests
per row, the probability of any failure is bounded by
\begin{equation}\label{eq:prob1}
                  328b^2\exp(-b/3136).
\end{equation}
Fix heights passing all these tests.

\stage{Shifts}
For a fixed row the completed nonfinal walks now depend on separate
shifts and have sampled magnitudes at most two. Let $Y_j$ be the
sampled sum of walk $j$. A sign in a main walk at unshifted position $s$ is sampled
when $s+2t_j\equiv0\pmod d$. This has either no solution or one
residue class modulo $d/\gcd(2,d)$. For odd $d$ all signs are eligible
for sampling. For even $d$ exactly the even positions are eligible.
Their sum is zero in either case, by return to the start or by the
step-two calculation.

The counts of favorable shifts among $3b$ choices differ by at
most one between eligible positions. Subtract their common
minimum. At most $2b$ signs of either kind can remain, since
the walk has length at most $4b$ and total sum zero. This gives
$|\E Y_j|\le2/3$.

A second bound uses the period $P=d/\gcd(2,d)$. The sum of
$Y_j$ over a full period of shifts is zero by the preceding
parity calculation. Discard full periods and let $r$ shifts
remain. The sum over these shifts has magnitude at most $2r$.
It is also the negative of the sum over the complementary
$P-r$ shifts in a period, so its magnitude is at most
$2(P-r)$. Since the smaller bound is at most $P$, we obtain
\begin{equation}\label{eq:bias}
                 |\E Y_j|\le\min\{2/3,d/(3b)\}.
\end{equation}
Apply \eqref{eq:tail} to each initial sum of completed nonfinal
walks with $N\le b$, $a=2$ and $z=b/20$. The probability that
some centered sum exceeds the allowance in magnitude is at most
\begin{equation}\label{eq:prob2}
                     328b^2\exp(-b/3200).
\end{equation}
Fix shifts passing all these tests. We count the terminal walk
as a separate piece even at its end.

\stage{Padding signs}
Treat the two linked optional pairs as one variable, recorded at completion
of the second pair. Until then, a completed first pair contributes at
most one in magnitude. In order of completion, the recorded variables
are $a_i\eps_i$ for independent fair signs $\eps_i$. In a two-run
block the counts of multiples of $d$ in adjacent equal-length intervals
differ by at most one. Thus $|a_i|\le1$. For capacity-one blocks and
linked pairs $|a_i|\le2$.

Write $V_d=\sum_i a_i^2$. A stretch of length $s$ at capacity $k\ge2$
costs at most $s/(2K)+1=c(k)s+1$ in $V_d$, counting a possible
short last block. At capacity one the cost is at most $s$. In each
gap allow two stretches and a cost of four for the linked pairs.
Using \eqref{eq:weight} and $2\floor{b/2}\ge b-1$ gives
\begin{equation}\label{eq:var}
 \begin{split}
 V_d&\le\frac{X}{2(b-1)}+1+75b(5/2+\tfrac12\log b)+6b\\
    &<b(275+38\log b).
 \end{split}
\end{equation}
Indeed $X\le160b^2$ and $80b^2/(b-1)+1<80b+82$.

For $d>b$ we also have
\begin{equation}\label{eq:support}
     V_d\le\floor{n/d}+2(M-1)<163b .
\end{equation}
Indeed, let $s_i$ be the number of sampled positions in the
support of the $i$th padding variable. In a two-run block
$a_i^2\le s_i$ since $|a_i|\le1$. A four-position block at
capacity one has at most one sampled position when $d>b$.
A linked pair of pairs has at most two, one from each pair,
so $a_i^2\le s_i+2$ there. These supports are disjoint and
there are at most $M-1$ linked variables. Use
$n\le160b^2+4b$ to conclude.

For the recorded sums $S_i=\sum_{h\le i}a_h\eps_h$ we have
\[
 \Pr\!\left(\max_i |S_i|>z\right)\le2\exp(-z^2/(2V_d))
\]
when $V_d>0$, with zero failure probability otherwise. To see this,
condition on the first crossing of $z$ from below. For $t>0$,
the conditional expectation of $\exp(t S_{\rm last})$ there is
at least $\exp(tz)$, by independence and centering of the remaining
terms. The unconditional expectation is at most $\exp(t^2 V_d/2)$
by $\cosh u\le\exp(u^2/2)$. Sum over the disjoint first crossings,
optimize at $t=z/V_d$ and repeat for $-S_i$. This gives one failure
event per row, regardless of the number of blocks.

\subsection{Choosing the three error allowances}

For clarity, fix a relevant row $d\ge3$ and let $R_d(t)$ be its
sum through position $t$ of the word. Write $Q_d(t)$ for the
contribution of completed quartets, $J(t)$ for the number of
completed nonfinal walks, and $\nu(t)$ for the number of recorded
padding variables. With $\bar Y_{j,d}$ denoting the mean of $Y_j$ for the fixed heights,
we have
\begin{equation}\label{eq:account}
 R_d(t)=Q_d(t)+\sum_{j\le J(t)}(Y_j-\bar Y_{j,d})
          +\sum_{j\le J(t)}\bar Y_{j,d}+S_{\nu(t)}+E_d(t).
\end{equation}
The remainder contains at most one partial piece or the terminal
walk, and at most one completed first pair waiting for its second
pair. Thus $|E_d(t)|\le2b/d+4$ by Lemma~\ref{lem:even}.

The two terms that compete for space are the bias of completed
walks and the cost of the incomplete piece. By \eqref{eq:bias}
their combined contribution, in units of $b$ and apart from $4/b$,
is at most
\[
 \frac2d+\min\left\{\frac23,\frac{d}{3b}\right\}
 \le
 \begin{cases}
 2/3+2/b & 3\le d\le5\ \text{or}\ d>b,\\
 1/3+2/b & 6\le d\le b .
 \end{cases}
\]
For the middle range use convexity of $2/d+d/(3b)$, whose values
at $6$ and $b$ agree. This leaves a larger allowance for the
padding in that range. For the other two ranges we use the small
number of rows or the sharper variance estimate \eqref{eq:support}.

Put $\alpha=49/200$, $\beta=11/20$ and $K(b)=275+38\log b$.
By \eqref{eq:var}, \eqref{eq:support} and the maximal inequality,
the contributions to the padding failure probability are bounded
as follows. Only rows with more than $b$ terms are tested.
\begin{equation}\label{eq:prob3}
\begin{array}{ccc}
\toprule
 \text{Steps}& z &\text{Upper bound}\\
\midrule
 3\le d\le5 & \alpha b & 6\exp(-\alpha^2 b/(2K(b)))\\
 6\le d\le b & \beta b & 328b\exp(-\beta^2 b/(2K(b)))\\
 d>b & \alpha b &328b\exp(-\alpha^2 b/326)\\
\bottomrule
\end{array}
\end{equation}
All three entries belong to the same stage and must be added.

\stage{Endpoint and monotonicity}
All five bounds in \eqref{eq:prob1}, \eqref{eq:prob2}
and \eqref{eq:prob3} together are less than one. To check the
endpoint, put $B=B_0$ and $u=271/100$. The exponential series
through $1/5!$ gives $e>u$. Since $B<u^{12}$, we have $K(B)<731$.
At $B$ the five positive exponents, in order, satisfy
\[
 \frac{B}{3136}>31,\quad \frac{B}{3200}>31,\quad
 \frac{\alpha^2B}{1462}>4,\quad
 \frac{\beta^2B}{1462}>20,\quad
 \frac{\alpha^2B}{326}>18 .
\]
Here we have replaced $2K(B)$ by its upper bound $1462$.
The sum of the five failure bounds is therefore less than
\[
       \frac{656B^2}{u^{31}}+\frac6{u^4}
         +\frac{328B}{u^{20}}+\frac{328B}{u^{18}}
       <\frac{24}{25}.
\]
The final comparison is an integer inequality upon multiplication
by $25\cdot271^{31}$.

Each of the five original bounds decreases thereafter. For the
first two, the logarithmic derivatives with respect to $b$ are
$2/b-1/3136$ and $2/b-1/3200$. For $E=\gamma b/K(b)$,
$\gamma>0$, we have
\[
                \frac{dE}{d\log b}=E\left(1-\frac{38}{K(b)}\right)>0.
\]
This suffices for the first padding range. In the middle range
the derivative exceeds $20(1-38/275)>1$, absorbing the factor
$b$. In the last range the exponent is linear in $b$ and
already exceeds one at $B$. The bounds are uniform in all
earlier successful choices, so they can also be summed by
partitioning according to the first unsuccessful stage.

\stage{All prefixes}
Choose the heights, shifts and padding in this order. Each
stage has positive probability of success conditional on the choices
already made. For a successful choice, \eqref{eq:account} gives
\begin{equation}\label{eq:final}
\begin{split}
 \frac{|R_d(t)|}{b}
 &\le\frac1{28}+\frac1{20}+\frac6b+
 \begin{cases}
  \alpha+2/3 & 3\le d\le5\ \text{or}\ d>b,\\
  \beta+1/3 & 6\le d\le b
 \end{cases}\\
 &\le \frac{1047313}{1050000}<1.
\end{split}
\end{equation}
Together with the ordinary and even rows and the automatic short
rows, this proves the asserted bound. The primes were chosen
before the corridor was specified. Only the signs and the end
of the word need to depend on it.

\subsection{Making the choices deterministic}

Sieve through $X=O(b^2)$ and compare the weighted windows using
rational arithmetic. At each of the three stages, use as objective
the conditional expected number of failed tests in that stage.
Initially it is less than one. For the next variable some value cannot
increase it, since the current expectation is the average over its
values. Fix such a value and iterate. With no variables left the
objective is a nonnegative integer below one.

For the first two stages compute each test probability separately by
convolution of the remaining independent integer contributions,
grouping heights as above. In the shift tests the centering is always
by the original mean after fixing heights, with denominator dividing
$3b$. For the padding stage assign each row the threshold in
\eqref{eq:prob3} and propagate the distribution of each row sum
in completion order, making a threshold crossing an absorbing failure
state. A fixed variable has a deterministic transition. Neither
linearity of expectation nor this procedure requires independence
between different rows.

There are $O(b^2)$ positions, polynomially many tests and polynomially
many possible integer partial sums. A variable has at most $3b$
values. The counts of assignments therefore have $O(b^2\log b)$
bits, and the common denominators at each stage can be taken to
be the number of remaining assignments. The rational weights also
have polynomial bit length. This proves the algorithmic assertion
of Theorem~\ref{thm:large}.

\section{Further questions}

For three slots, Theorem~\ref{thm:three} reduces the leading
coefficient of the worst-case length from five to three. For
fixed $m\ge4$, what is the growth of $\max_{\calC}u_b(\calC)$
as $b$ tends to infinity? Do all nonconstant singletons still
have the same leading coefficient? A short template permits
only a few rows to reject fillings, but a swap can now be
detected on several of them.

Does $s_b(\calC)=o_b(\calC)$ hold for every corridor when
$m\le b<2m-3$? By Example~\ref{ex:tie}, even if the answer is
yes, an algorithm must take care in choosing among shortest
ordinary templates.

Does $\Nstar(b,m)=H_b(m)$ hold for every admissible pair with
$m\ge2$? The remaining pairs satisfy $m>10$ and
$12<b<7m$. Proposition~\ref{prop:space} isolates the remaining
issue. The greedy positions suffice for the ordinary row.
Strict inequality would require an obstruction on a nonordinary
row for every eligible list at the same budget. Below $100\,000$
even the general existence question in this range remains open.

\clearpage
\section*{Computational supplement}
\addcontentsline{toc}{section}{Computational supplement}

\stage{Scope of the computation}
In the bounded ranges of Theorem~\ref{thm:common}, the computer
checks the spacing budgets, the run inequalities and the existence
of witnesses where the run bound does not suffice. It also checks
the finite list of adjacent comparisons. No assertion that a
shorter word is impossible depends on a failed search.

\stage{Replaying the finite proof}
The directory \texttt{anc} contains \texttt{cases.csv} and the
programs needed to regenerate and check the triples in
Proposition~\ref{prop:finite}. Run \texttt{python -IB verify.py --full}
there with Python 3.11 or later and a C++17 compiler. The option
\texttt{--example} in place of \texttt{--full} restricts generation
to the two cases of the decrease. For example, the first of the
following records describes the cube on three sites at $b=3$,
and the second the alternating singleton on the same sites.
\[
 \begin{array}{lll}
 \texttt{000}&\texttt{111}&\texttt{{-}{-}++?{-}?+{-}+{-}+?}\\
 \texttt{101}&\texttt{101}&\texttt{{-}{-}{-}+?{-}?+++++?{-}{-}{-}{-}{-}}
 \end{array}
\]
Each record contains the two strings of boundary increments and
the template. No stored stream or external solver is required.

\stage{A second check}
The optional driver \texttt{truth.py} uses the same generator and
an alternative test. For each possible first prime, in increasing
order, it takes the least tail satisfying the spacing requirements
and checks eligibility at the resulting terminal budget. This is
sufficient because the least terminal budget is nondecreasing in
the first prime, and lengthening the tail cannot restore eligibility.
The checker \texttt{truth.cpp} records every path pair in a bitmap
and scans all $4^m$ pairs to verify coverage. In each gap the
extreme fixed heights determine ordinary acceptance for each of
the $2^m$ fillings. A bitwise comparison with the prescribed set
therefore tests all fillings without using Lemma~\ref{lem:turn}
or interval propagation. Long nonordinary rows are checked directly,
and the others are safe by length.

\stage{Checks of the analytic results}
The following tests are optional. Theorems~\ref{thm:sharp},
\ref{thm:one}, \ref{thm:three} and~\ref{thm:large} have analytic
proofs.
\begin{itemize}
\item \texttt{corridor.py} returns the $m$ signed lengths of
Section~\ref{sec:one} or the expanded word. A breadth-first
search on the number of slots used, the fixed sum and the set
of surviving fillings independently checks all $3\,418$
minima for $1\le m\le5$ and $m\le b\le9$. For the $2\,368$
cases with $b\ge\max(m,2m-3)$ every desired filling is also
tested on all rows.
\item \texttt{three.py} checks the upper constructions and
runs \texttt{three.cpp}. For each of the eight fillings the
latter stores the ordinary and even sums or a rejection flag.
These data and the number of slots determine all successors,
since any surviving ordinary sum determines time parity.
Breadth-first search through length $3b+2$ suffices to check
all extremizers among the 35 corridors, using the proved upper
bound $3b+3$ beyond the search horizon.
\item \texttt{threshold.py} verifies the rational inequalities at
$100\,000$ and gives separate rational enclosures for the logarithms.
It also tests the local sampling estimates on finite ranges of
walks, phases and padding blocks.
\end{itemize}
See \texttt{anc/README.txt} for commands and expected outputs.

\clearpage
\paragraph{Research process.}
Junwei Gan initiated the project and set the research objectives and
verification requirements. OpenAI Codex was used to develop the
constructions and proofs, search and check the literature, write and
run the computational tests, and draft and revise the manuscript.

\end{document}